\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\ifdefined\XeTeXversion
  \usepackage{lmodern}
  \usepackage{fontspec}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs,tikz,fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}

\hypersetup{
  pdftitle={Exact replenishment routing on a sparse warehouse benchmark},
  pdfauthor={Przemysław Lepiarz},
  pdfsubject={Futuriti Research FR-0004, version 1.0.0, 2026-12-28},
  pdfkeywords={inventory routing, warehouse replenishment, dynamic programming,
    mixed-integer optimization, computational reproducibility}
}
\newenvironment{resultblock}{%
  \par\medskip\noindent\begin{minipage}{\linewidth}%
}{\end{minipage}\par\medskip}
\newcommand{\resultcaption}[2]{\small\noindent\textbf{#1.}\enspace#2\par}

\begin{document}
\begin{center}
  {\small RESEARCH ARTICLE / PREPRINT\par}
  \medskip
  {\LARGE\bfseries Exact replenishment routing on a\par
    sparse warehouse benchmark\par}
  \medskip
  {\large\itshape A joint inventory and routing formulation for the Bath instances\par}
  \medskip
  {\large Przemys\l{}aw Lepiarz\par}
  Futuriti Research \enspace\textperiodcentered\enspace
    \href{mailto:research@futuriti.pl}{research@futuriti.pl}\par
  \href{https://orcid.org/0009-0005-2458-2994}{ORCID 0009-0005-2458-2994}
    \enspace\textperiodcentered\enspace 28 December 2026\par
  {\small FR-0004 \enspace\textperiodcentered\enspace Version 1.0.0
    \enspace\textperiodcentered\enspace
    \href{https://doi.org/10.5281/zenodo.25719181}{doi:10.5281/zenodo.25719181}\par}
\end{center}
\medskip
\hrule
\medskip

\begin{quote}\small
\textbf{Abstract.} We couple replenishment dates and warehouse tours through shared visit
decisions. On the 40 large Bath instances with a nominal 25 items per cycle, mixed-integer
optimization gives a total of 34,254 distance units, with matching numerical bounds in every
case. We compare four two-stage policies that order slots before scheduling. Using one
optimal schedule per order, joint optimization reduces aggregate travel by 2.34\% to 3.32\%
and improves every file for each policy. For one order, choosing the most favorable optimal
schedule lowers the reduction from 2.71\% to 1.96\%. Joint optimization still improves all 40
files. We use the archived distance matrices and file-specific limits.
\end{quote}

{\small \textbf{Keywords}   Inventory routing, warehouse replenishment, dynamic programming,
mixed-integer optimization, computational reproducibility\par}

\section{Introduction}

A replenishment worker can defer a delivery until a slot is about to run out. Delivering
earlier may avoid a later detour, but it also consumes vehicle capacity in a different cycle.
The decision concerns both the dates of the visits and the cost of the tours that connect
them.

\c{C}elik, Archetti and S\"{u}ral [1] formulate the storage replenishment routing problem as
an integrated integer program. Their heuristic fixes a visit order, schedules the deliveries
and then improves each tour. Once dates have been fixed, even an exact router cannot move a
visit to another cycle. We compare their approach under four explicit ordering rules with a
model that keeps the dates and routes linked.

\c{C}elik et al. [1] adapt the a priori heuristic of Solyal\i{} and S\"{u}ral [5] and credit
P\i{}nar and S\"{u}ral [10] with the strong inventory-routing formulation. Ratliff and
Rosenthal [3] optimize travel for a fixed set of stops. He\ss{}ler and Irnich [6] add
coverage constraints to a routing state graph for scattered picking. We link a date network
for each slot to a spatial network for each cycle and test the resulting formulation on the
Bath archive [4].

Related exact routing models address multi-block picking [7], single-picker routing [8] and
replenishment in scattered storage [9]. Our experiment concerns full refills in a single
block. Section 5 compares the four orders and examines schedule ties. Sections 6 and 7
examine fidelity to published results and sensitivity to tie breaking.

\section{The matrix-cost problem}

\subsection{Timing, inventories and travel}

Let \(i\) index forward slots, one per item, and \(t\) index cycles 1 through \(T\). Slot
\(i\) has capacity \(U_{i}\) and starts with \(s_{i0}\) units. The reserve receives
\(a_{it}\) before replenishment. Demand \(d_{it}\) is picked after the tour. Write \(z_{it}\)
for a binary visit decision and \(q_{it}\) for the delivered quantity. The balances are

\begin{equation}
q_{it} = z_{it}(U_i-s_{i,t-1}),
\qquad s_{it} = s_{i,t-1}+q_{it}-d_{it},
\end{equation}

\begin{equation}
r_{it} = r_{i,t-1}+a_{it}-q_{it}, \qquad r_{i0}=0.
\end{equation}

Both stocks must remain nonnegative. A visit fills the slot. There is no terminal stock
target. A cycle has one closed depot tour, possibly empty, and each selected slot receives at
most one delivery. Passing a slot without serving it is allowed. The sum of delivered
quantities cannot exceed the file limit \(Q\). Tour cost \(D_{t}\) is the sum of consecutive
entries of the archived distance matrix, including the return to the depot.

\begin{equation}
\text{minimize } \sum_t D_t
\quad \text{subject to } D_t \le L,\quad \sum_i q_{it} \le Q
\quad \text{for each } t.
\end{equation}

We use the numerical limit \(L\) in the file and no separate service charge. We call this the
\emph{matrix-cost model}. Its units are not interpreted as seconds or minutes. Appendix A
examines a physical-time interpretation separately.

\subsection{A check on the reserve convention}

\textbf{Proposition 1.} \emph{Put} \(b_i=U_i-s_{i0}\). \emph{If each demand is at most}
\(2b_i\) \emph{and receipts of} \(6b_i\) \emph{arrive before cycles 1, 4, 7, \ldots{},
reserve stock cannot bind.}

\emph{Proof.} Cumulative deliveries through cycle \(t\) cannot exceed the initial shortfall
plus demand through \(t-1\). In the \(k\)th three-cycle block, \(t\le 3k\). The bound is at
most \((6k-1)b_i\), strictly below receipts of \(6kb_i\) for positive \(b_{i}\). The zero
case is immediate.  \hfill\(\square\)

Every one of the 170,250 item records satisfies these hypotheses. The data also pass the
prefix test with fivefold receipts every third cycle, as described in [1, Section 5.1]. The
per-cycle interpretation of [2, Appendix B] is more generous. Neither change, nor an
additional initial receipt, affects feasibility through reserve scarcity under this event
order. Delayed receipts would require a new check.

\subsection{Warehouse geometry and replication units}

The archive [4] contains 300 small files with 25 to 150 slots and 3 to 15 cycles. The
remaining 320 have 450 slots and 15 cycles. We retain all named files to match the published
group weights. There are 615 distinct file contents by SHA-256. All repeated contents occur
among the small files.

The large warehouse has 30 aisles of 15 slots each. The depot is on the front cross aisle at
aisle 15, counting from one. In doubled matrix units the aisle spacing is 5, consecutive
slots are 2 apart, and the two cross aisles are 30 apart. Small files use a height of 60 and
a corner depot. Every pairwise distance is checked against the reconstructed grid before
using the spatial formulation.

\section{Coupled path formulation}

\subsection{A time network for each item}

Following [10] as adapted in [1, Section 4], use source 0, nodes for visits in cycles 1
through \(T\), and sink \(T+1\). Write \(F_i(u)\) for demand through cycle \(u\), with
\(F_i(0)=0\). A transition from a previous visit \(k\) to a later node \(t\) has shortfall

\begin{equation}
\begin{aligned}
  w_i(0,t) &= b_i + F_i(t-1),\\
  w_i(k,t) &= F_i(t-1) - F_i(k-1) \qquad \text{for } k>0.
\end{aligned}
\end{equation}

Keep the transition if the shortfall is at most capacity. At a real visit the shortfall is
the quantity delivered. At the sink the test only checks whether stock lasts to the end. For
a real visit, cumulative receipts through \(t\) must cover \(b_i+F_i(t-1)\). One unit of flow
traverses this network, with inflow and outflow at each visit node equal to \(z_{it}\). The
load in (3) is a weighted sum of incoming arc flows.

\subsection{A spatial network for each cycle}

We adapt the coverage idea of [6] to each cycle. We sweep successive aisle segments and
horizontal links. At the frontier we record the active vertices, the parity of their degrees
and the partition into connected components. Each transition inserts zero, one or two copies
of the next edge. A vertex leaving the frontier must have even degree. A component may close
only if it is the entire tour and all subsequent edge multiplicities are zero. The depot must
be included. An isolated depot represents the empty tour.

Let \(y_{et}\) be a unit path flow on the resulting layered graph. Transition \(e\) has
travel cost \(c_{e}\) and marks \(h_{ie}=1\) if slot \(i\) leaves the frontier incident to a
used edge. The linking and cost constraints are

\begin{equation}
z_{it} \le \sum_e h_{ie}y_{et}, \qquad D_t = \sum_e c_e y_{et}.
\end{equation}

\subsection{Why continuous path flows suffice}

\textbf{Proposition 2.} \emph{Under the verified grid metric, the coupled formulation with
binary visits and continuous path flows has the optimum of (1)--(3).}

\emph{Proof.} An inventory flow decomposes into paths. A binary visit with unit inflow lies
on every positive-weight path. Hence all paths use the same ordered dates and amounts. Each
slot leaves the frontier once, so a path marks it at most once. By (5), every positive-weight
spatial path therefore covers every required slot. The cheapest such path respects the length
limit because it costs at most the flow average. Its connected even multigraph admits an
Euler tour. Shortcuts between required slots cannot raise cost. Conversely, expand any matrix
tour into shortest grid paths. If an edge occurs at least three times, remove two copies,
preserving connectivity and parity. The sweep can encode the remaining walk. A feasible
schedule supplies the time paths by (4). Both transformations are cost nonincreasing.
\hfill\(\square\)

\subsection{Computational scope}

Each item has \(O(T^2)\) time arcs. Two cross aisles suffice to bound the frontier size
independently of warehouse width. \c{C}elik et al. [1, Theorem 4] prove strong NP-hardness
for the general family with at least three cycles, even without the load limit. Their
reduction varies the number of cycles.

\section{Optimal costs for forty large instances}

The large files have 450 slots and 15 cycles. The nominal 25-item subset contains four demand
patterns and ten files per pattern. This is the entire large subset for which the headers
give both \(L=500\) and \(Q=1{,}500\), the limits specified in [1, Section 5.2]. We selected
this subset after inspecting the headers. Its sparse demand makes it especially amenable to
exact optimization.

\subsection{Reducing the model}

If an item's initial stock covers its demand over the horizon, omit it from the decision set.
Deleting its visits leaves enough stock, frees vehicle capacity and cannot increase travel by
the triangle inequality. Physical paths may still pass its slot. For a smaller formulation we
may also discard zero-quantity visits and all future visits from any inventory node that can
already reach the sink. These restrictions preserve at least one optimum.

\begin{resultblock}
\resultcaption{Table~1}{
Optimal matrix costs. Columns give the demand patterns used in the archive. Rows give the
four-digit suffix of each file within the corresponding folder. All entries use the full
15-cycle horizon.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\textbf{No.} & \textbf{Uniform} & \textbf{20--40} & \textbf{20--60} & \textbf{20--80} \\
\midrule
0001 & 1,059 & 845 & 880 & 682 \\
0002 & 963 & 995 & 871 & 664 \\
0003 & 1,314 & 1,149 & 720 & 699 \\
0004 & 963 & 736 & 876 & 755 \\
0005 & 954 & 714 & 835 & 846 \\
0006 & 958 & 734 & 808 & 674 \\
0007 & 1,055 & 754 & 1,050 & 677 \\
0008 & 929 & 927 & 850 & 740 \\
0009 & 853 & 919 & 664 & 727 \\
0010 & 897 & 850 & 765 & 903 \\
\midrule
\textbf{Total} & \textbf{9,945} & \textbf{8,623} & \textbf{8,319} & \textbf{7,367} \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

\subsection{Closing the remaining gaps}

HiGHS reported optimality for 37 files under an initial 120-second limit per file. We then
constrained three unresolved models to improve their incumbent by at least one matrix unit.
On the doubled grid the length of an edge modulo two equals the change in the sum of its
endpoint coordinates modulo two. These changes cancel on a closed walk. A strict improvement
thus saves at least one matrix unit.

For ID 124 the cutoff excluded all costs below 714. For ID 149 the solver improved 905 to 903
and closed the gap. For ID 123, the 20--40 file ending in 0004, a further solve of the
reduced model without a cutoff closed at 736 in 119.24 seconds under a 900-second budget.
SCIP also found the constraint cost \(\le735\) infeasible on the same formulation in 108
seconds. The route replay uses the original matrix.

The four columns sum to \textbf{34,254}. Section 5 compares these costs with individually
replayed plans using identical file limits. All optimality claims are numerical and subject
to solver tolerances. The archived plans supply upper bounds that can be checked without an
optimizer.

\section{Four two-stage replenishment policies}

\subsection{Constructing the initial order}

Each policy starts with a single tour. It then minimizes total travel by choosing
replenishment dates while preserving that order in each cycle. Finally it reroutes each
selected set optimally. The inventories, depot and limits are identical to those of the joint
model. We vary both the construction rule and the set of slots used to construct the tour.

\textbf{Demand} includes every slot with a positive pick over the horizon, following [1,
Section 4]. \textbf{Active} includes only slots whose total demand exceeds initial stock. For
Demand we first form the complete order and only then project it onto the active slots.
Section 4.1 justifies omitting inactive deliveries. Removing a slot before forming an order
can change the relative positions of other slots.

\textbf{Largest gap (LG).} Traverse the outermost occupied aisles fully. In intermediate
aisles omit the first maximum gap measured from the front, counting end gaps. Follow the rear
branches left to right and the front branches right to left. Start the sequence at the depot
on the front return leg. \textbf{Exact tour (RR).} Use the spatial dynamic program of Section
3 in the tradition of [3]. When several shortest tours exist, the stored traversal fixes one
order.

\subsection{Paired results using one first-stage optimum}

\begin{resultblock}
\resultcaption{Table~2}{
Totals over 40 files. Saving is the difference from 34,254 divided by the rerouted total. The
range gives absolute differences per file. Wins count strictly lower joint costs.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\textbf{Order} & \textbf{Slots} & \textbf{Stage one} & \textbf{Rerouted} & \textbf{Saving} & \textbf{Range} & \textbf{Wins} \\
\midrule
LG & Active & 36,138 & 35,208 & 2.71\% & 6--44 & 40/40 \\
LG & Demand & 36,490 & 35,430 & 3.32\% & 5--66 & 40/40 \\
RR & Active & 35,588 & 35,075 & 2.34\% & 6--37 & 40/40 \\
RR & Demand & 36,591 & 35,309 & 2.99\% & 4--67 & 40/40 \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

For each order we use the optimal schedule returned by HiGHS with one thread, seed zero and a
900-second limit per file. The joint plan improves every comparison. The four totals imply
reductions of 2.34\% to 3.32\%. RR on active slots is strongest in aggregate. Even choosing
the cheapest of the four returned plans separately for each file gives 34,872, a reduction of
1.77\% for the joint model.

These results compare specified implementations. They do not measure an intrinsic cost of
imposing an order. In [1, Section 5.1], RR was stronger before rerouting on the small
instances, whereas improved LG outperformed improved RR by 0.52\% on average. Figure 8 of [1]
uses improved LG. The historical comparison is confined to Supplement S1.

\subsection{When first-stage schedules tie}

Two schedules can attain the same minimum under an order yet have different costs after
rerouting. Fix the active-slot LG order in Table 2, including the first maximum gap. Denote
the minimum ordered cost by \(P\). Add the ordered subsequence constraints to the joint
model, impose both tour limits in every cycle and cap total ordered travel at \(P\).
Minimizing unrestricted travel over this set gives the most favorable rerouted cost among all
first-stage minimizers for this order.

The deletions in Section 4.1 preserve feasibility and cannot increase either cost. Applied to
a first-stage minimizer, they leave its ordered cost at \(P\) by optimality. Hence the
reduced model retains a minimizer with the best rerouted cost.

\subsubsection*{Feasible schedules and numerical bounds}

Starting from the returned schedule, we try adding, deleting or moving one visit. If none
helps, we try moving two visits together or exchanging dates across cycles. Each move must
preserve \(P\), stock feasibility, loads and ordered length limits. We reroute changed cycles
and choose a largest strict improvement in the current neighborhood until no move helps.

For seven computationally difficult files we add two bounds on the rerouted objective. The
unrestricted joint optimum is a lower bound because we have imposed additional constraints.
The locally improved schedule attains \(P\), so its rerouted cost is a feasible upper bound.
These rows preserve the optimal value. Supplement S3 marks the seven files.

\begin{resultblock}
\resultcaption{Table~3}{
Active-slot LG, ten files per demand pattern. Returned, Local edits and Favorable give
rerouted costs at the same minimum ordered cost. Saving equals Favorable less Joint. Wins
count positive differences.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\textbf{Demand} & \textbf{Joint} & \textbf{Returned} & \textbf{Local edits} & \textbf{Favorable} & \textbf{Saving} & \textbf{Wins} \\
\midrule
Uniform & 9,945 & 10,140 & 10,112 & 10,080 & 135 & 10/10 \\
20--40 & 8,623 & 8,869 & 8,807 & 8,774 & 151 & 10/10 \\
20--60 & 8,319 & 8,631 & 8,596 & 8,551 & 232 & 10/10 \\
20--80 & 7,367 & 7,568 & 7,564 & 7,534 & 167 & 10/10 \\
\midrule
\textbf{All} & \textbf{34,254} & \textbf{35,208} & \textbf{35,079} & \textbf{34,939} & \textbf{685} & \textbf{40/40} \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

\subsubsection*{Comparison across files}

The tie model closed on all 40 files within solver tolerances. Choosing the most favorable
schedule reduced total travel by 269 units to \textbf{34,939}. Joint optimization still saved
685 units (1.96\%), with paired differences from 1 to 38.

Choosing the cheapest available plan separately for each file gives 34,780 units. This
comparison combines favorable active LG with the three other returned schedules in Table 2.
The joint plan saves 526 units (1.51\%) and improves every file. This selection uses
hindsight. We did not optimize schedule ties for the other three orders.

\section{How closely does LG+ reproduce the literature?}

Table 3 of [1] gives gaps to the study's own optimum. We compare every shared file with our
earlier three-cycle experiment. It used the first largest gap, the original corner depot and
all slots. We compare percentages to avoid treating inferred costs as published observations.
Each local gap is 100 times the excess of LG+ over the local optimum, divided by that
optimum.

\begin{resultblock}
\resultcaption{Table~4}{
All 17 shared files. The last column compares gaps at the precision of [1]. ``Lower'' and
``higher'' describe the reconstructed percentage. Costs in columns two and three use the
archived matrix.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\textbf{Instance} & \textbf{Joint} & \textbf{LG+ here} & \textbf{Gap here} & \textbf{Gap in [1]} & \textbf{Comparison} \\
\midrule
i25-t03-01 & 823 & 841 & 2.19\% & 2.19\% & equal \\
i25-t03-02 & 920 & 920 & 0.00\% & 0.00\% & equal \\
i25-t03-03 & 756 & 768 & 1.59\% & 1.59\% & equal \\
i25-t03-04 & 799 & 805 & 0.75\% & 0.75\% & equal \\
i25-t03-05 & 694 & 703 & 1.30\% & 2.31\% & lower \\
i25-t03-06 & 894 & 914 & 2.24\% & 2.24\% & equal \\
i25-t03-07 & 695 & 695 & 0.00\% & 0.43\% & lower \\
i25-t03-08 & 641 & 641 & 0.00\% & 0.00\% & equal \\
i25-t03-09 & 789 & 797 & 1.01\% & 0.51\% & higher \\
i25-t03-10 & 729 & 729 & 0.00\% & 1.65\% & lower \\
i50-t03-03 & 1060 & 1060 & 0.00\% & 0.00\% & equal \\
i50-t03-04 & 980 & 987 & 0.71\% & 0.71\% & equal \\
i50-t03-06 & 1046 & 1057 & 1.05\% & 1.05\% & equal \\
i50-t03-07 & 967 & 993 & 2.69\% & 2.69\% & equal \\
i50-t03-08 & 1080 & 1115 & 3.24\% & 3.24\% & equal \\
i50-t03-09 & 1166 & 1171 & 0.43\% & 0.43\% & equal \\
i50-t03-10 & 1106 & 1108 & 0.18\% & 0.90\% & lower \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

Twelve gaps agree at printed precision. Four are lower here and one is higher. On i25-t03-09
our cost is 797 against an implied 793 if both optima coincide. This mixed result precludes
treating our LG+ as an exact copy of the historical implementation. Appendix B examines the
published diagrams for one of the twelve matches.

\subsection{All forty rows with reported optima}

The 40 files solved by CPLEX in Table 3 of [1] also have numerical optima here. Across all
six heuristic columns, every one of the 238 printed gaps is compatible with our optimum and
an integer heuristic cost. We test every positive integer optimum \(z\) under the file limit
of 500 times the horizon. For each gap \(g\) in hundredths of a percentage point we require a
nonnegative integer excess \(m\) with \(2\lvert 10{,}000m-gz\rvert\le z\) and the same cap on
\(z+m\).

Twenty rows identify a unique denominator under these assumptions. The other twenty admit
several. For i25-t03-08, costs 641, 962 and 1,282 fit. This checks arithmetic consistency.
Only a matching objective and protocol would establish equivalence.

\section{Sensitivity to favorable tie breaking}

Section 5.3 fixes one ordering and explores schedule ties. For the ten smaller i75-t03 files,
we can additionally enumerate ties in the largest gaps. We include all slots. These files lie
outside Table 3 of [1].

\subsection{Giving the two-stage procedure favorable ties}

Traverse the first and last occupied aisles fully. In each intermediate occupied aisle omit a
largest gap between successive slots or an end and its nearest slot. Enumerate tied gap
choices. For each resulting order, minimize the total distance of its period subsequences
subject to the same inventories and limits. Retain the optimal first-stage cost as a ceiling
in the joint model. Keeping both sets of length constraints, minimize the cost after
unconstrained reordering within each period. Finally take the minimum over orders.

This gives the most favorable rerouted cost among all first-stage minimizers in the
enumerated ordering family. It avoids attributing a poor tie choice to the method. It does
not cover every possible implementation of largest gap.

\begin{resultblock}
\resultcaption{Table~5}{
A paired comparison on i75-t03. ``Default'' uses the first maximum gap. ``Best tie''
minimizes over tied orders and first-stage solutions. Difference equals best tie less joint
cost.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\textbf{Case} & \textbf{Orders} & \textbf{LG+ default} & \textbf{LG+ best tie} & \textbf{Joint} & \textbf{Difference} \\
\midrule
01 & 4 & 1,333 & 1,325 & 1,314 & 11 \\
02 & 1 & 1,315 & 1,315 & 1,310 & 5 \\
03 & 4 & 1,171 & 1,162 & 1,159 & 3 \\
04 & 1 & 1,412 & 1,400 & 1,383 & 17 \\
05 & 8 & 1,383 & 1,370 & 1,350 & 20 \\
06 & 2 & 1,167 & 1,163 & 1,156 & 7 \\
07 & 1 & 1,323 & 1,322 & 1,304 & 18 \\
08 & 4 & 1,418 & 1,404 & 1,390 & 14 \\
09 & 1 & 1,423 & 1,423 & 1,399 & 24 \\
10 & 2 & 1,404 & 1,398 & 1,396 & 2 \\
\midrule
\textbf{Total} & \textbf{28} & \textbf{13,349} & \textbf{13,282} & \textbf{13,161} & \textbf{121} \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

The joint solution improves all ten pairs by 2 to 24 units. The reduction from the favorable
total is 121/13,282 = 0.911\%. The mean paired difference is 12.1 units, with sample standard
deviation 7.67. These descriptive results refer to the ten fixed files. No claim about a new
warehouse population follows from the sample.

\subsection{What changes in a warehouse?}

In file 09, slot 1 starts with 26 units, holds 39 and faces demand 13, 11 and 15. The
reconstructed procedure refills 37 units in cycle 3. The joint plan delivers 26 in cycle 2.
Stock after the last pick is 13 rather than 24. Across the complete schedule the tour total
falls from 1,423 to 1,399. Other slots change too. A single shifted visit cannot be credited
with the full saving.

\section{Scope of the evidence}

\subsection{Numerical evidence}

We ran up to two single-threaded jobs on an Intel Core i7-13700H with Python 3.14.3 and SciPy
1.18.1 (HiGHS). The joint solves and cutoff tests took 1,667 + 330 = 1,997 seconds summed
over files, 3.66 times the 544.9 seconds for active LG scheduling. Including the
119.24-second joint recheck raises the ratio to 3.88. Both ratios exclude rerouting, SCIP and
tie analysis. The 40 tie models took a further 9,035 seconds summed over files.

We replay 620 plans over 7,500 cycles against the raw matrices, checking stocks, receipts,
loads and travel. We also check both stages of 160 ordered comparisons, the local edits, 40
favorable schedules and 17 calibration cases.

We have matching numerical bounds for 94 files. These include the 40 in Table 1, the 40 in
[1, Table 3] and 14 further small files (i25-t12-09, i50-t03-01, 02 and 05, and all ten
i75-t03 files). SCIP 10.1.1 excluded cheaper plans for 30 small files and ID 123 using the
same model generator. Solver agreement cannot detect a shared modelling error.

\begin{resultblock}
\resultcaption{Table~6}{
The 526 open files. The pooled gap is 100 times one minus the ratio of summed archived lower
estimates to summed plan costs. The last column maximizes the corresponding per-file
percentage.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\textbf{Files} & \textbf{Count} & \textbf{Plan total} & \textbf{Bound total} & \textbf{Pooled gap} & \textbf{Max. gap} \\
\midrule
Large & 280 & 1,101,372 & 1,021,722 & 7.23\% & 9.67\% \\
Small & 246 & 1,185,138 & 1,128,150 & 4.81\% & 13.54\% \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

Replay verifies the plans. It does not certify the archived lower estimates for open cases.
Supplement S1 reports these plans without ranking algorithms.

\subsection{Interpretation}

The joint solution improves all 40 files for each tested policy. The 1.96\% reduction holds
for one fixed order with favorable schedule ties. The 1.51\% comparison uses a different
selection rule and leaves three sets of ties unexplored.

Comparisons with historical aggregates remain conditional. Appendix A shows how a first-cycle
rule can nearly reproduce one control curve while causing stockouts. Appendix C examines a
published lower bound. Deployment would require travel speeds, handling times and stock
availability.

\subsubsection*{Data and disclosure}

{\small The unchanged Bath archive [4] is distributed under CC BY 4.0. All cases are generated. No
production savings were measured. OpenAI Codex assisted with implementation, computation,
verification and writing. Claude (Anthropic) reviewed successive versions, ran computations
with the same model generator and proposed the first-cycle hypothesis in Appendix A, the
matched 40-file comparison, the ordering variants and the tie analysis.\par}

\subsubsection*{Reproduction guide}

Run check.py, example.py, public\_audit.py, revision.py, sensitivity.py and audit\_ties.py
from the package root with the code/ prefix. These checks replay plans, compare numerical
bounds with costs and rebuild the tables. The README gives separate instructions for solving
the models again with exact\_batch.py.

\href{https://github.com/Futuriti/research/tree/FR-0004-v1.0.0/studies/FR-0004-replenishment-routing}{FR-0004-v1.0.0 \textperiodcentered{} Source code, data and results at GitHub}
\enspace\textperiodcentered\enspace \href{https://doi.org/10.5281/zenodo.25719181}{doi:10.5281/zenodo.25719181}.

Table 2 divides savings by rerouted cost, as do the percentages in Section 5.3. Table 4 uses
the optimum as denominator. Table 6 uses feasible plan cost.

\subsubsection*{Supplementary material}

The supplement examines Figure 8 of [1] and Table G.5 of [2] under explicit assumptions.
Table S3 lists all 40 pairs from the tie experiment.

\clearpage
\appendix
\section*{Appendices}

\section{Testing the control policies}

\subsection{Physical units and feasibility}

The matrix matches the 1 m and 2.5 m spacings in [1, 2]. At 2 m/s, 500 matrix units
correspond to 250 seconds of travel before handling. A 500-second limit has a different
meaning. We retain the numerical headers as distance limits. At 30 seconds per service [2,
Appendix B], even the minimum refill counts alone exceed the nominal time budgets in 515
files.

\begin{resultblock}
\resultcaption{Table~7}{
Large-file limits. Each column covers forty files. In each starred column ten files use
1,000.}
\begin{center}
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\textbf{Demand size} & \textbf{25} & \textbf{50} & \textbf{75} & \textbf{100} & \textbf{150} & \textbf{200} & \textbf{250} & \textbf{300} \\
\midrule
File Q & 1,500 & 3,000 & 4,500 & 6,000 & 9,000 & 12,000 & 15,000 & 18,000 \\
File L & 500 & 500 & 750 & 750 & 1,000 & 1,250* & 1,500* & 1,750* \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

The text of [1, Section 5.2] gives common limits of 500 and 1,500. In 280 files the headers
differ. In 236, total demand net of available initial stock by item exceeds 15 loads of
1,500.

\subsection{Reconstructing Figure 8}

For Demand we tour all slots with positive demand. The other rules refill when projected
stock after the pick would be strictly below a threshold. We round fractional thresholds
down. Start 2 means no first-cycle refill, subtracting demand and carrying any deficit
forward. We route the sets optimally before testing feasibility. We fit these conventions
retrospectively.

\begin{resultblock}
\resultcaption{Table~8}{
Comparison with 32 plotted means per series, rounded to tenths. The total difference sums ten
times each signed mean residual. The maximum is in units per file.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\textbf{Policy} & \textbf{Start} & \textbf{Matches} & \textbf{Total difference} & \textbf{Max. absolute} \\
\midrule
Demand & 1 & 15 / 32 & 488 & 21.8 \\
Triggered-0 & 1 & 0 / 32 & 72,148 & 384.6 \\
Triggered-0 & 2 & 8 / 32 & 285 & 2.6 \\
Triggered-1/4 & 1 & 8 / 32 & 331 & 4.5 \\
Triggered-1/2 & 1 & 15 / 32 & 260 & 4.3 \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

For Triggered-0, starting in cycle 2 reduces the net discrepancy by 99.60\%. In the 20--60
group of size 250 and uniform group of size 200, reconstructed means become 7,099.4 and
7,101.9. Their order agrees with the plot. This convention leaves 7,135 negative balances in
317 large files after the first pick, including 137 in 37 sparse files. No small file has
this deficit.

The fractional rules fit better starting in cycle 1. Rounding up instead raises the net
discrepancies to 5,522 for one quarter and 1,582 for one half. Skipping the first refill
cycle with rounded-down thresholds undershoots by 109,850 and 140,738. Matrix travel closely
tracks the figure, but the control fits do not identify the original code or show that LG(H+)
allowed a shortage.

\section{Recovering published visit sets}

\subsection{A check against eighteen diagrams}

Appendix E of [2] illustrates six policies over three cycles of i50-t03-07. The diagrams
allow a check that a comparison of printed totals alone cannot supply. We identify the
replenished cells, test whether the resulting visits admit a feasible inventory history and
route those visits on the archived distance matrix.

We sample the centre of each shelf cell in the embedded rasters. Black cells indicate visits.
Black and grey cells together give 49 marked positions for 50 items. For each of the three
base policies the black cells coincide with those of its improved version, cycle by cycle. We
therefore evaluate the three improved versions, which permit rerouting after visits have been
fixed.

The registration requires two explicit assumptions. At aisle 10 the two marked rows, counted
from the front, are 22 and 26. The matrix places the two items at 21 and 25. We shift both
marks down one row. At aisle 2, row 26, a single marked cell corresponds to two items at the
same distance coordinates. We assign the mark to one item and leave the other unmarked.

Three pairs of items share coordinates. We test both assignments for each pair, keeping each
assignment fixed across all diagrams. Of eight assignments, two pass the stock, reserve, load
and travel checks for all three policies. They yield identical visit sets by item. We
recompute shortest tours for these sets. We make no inference about the precise order of
travel along the dashed lines.

\begin{resultblock}
\resultcaption{Table~9}{
Reconstructed matrix costs by cycle. The last column gives the values printed in Appendix E
of [2]. The entry for each policy uses its three improved-route panels.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\textbf{Policy} & \textbf{Figures} & \textbf{Cycle 1} & \textbf{Cycle 2} & \textbf{Cycle 3} & \textbf{Total} & \textbf{Published} \\
\midrule
RR+ & E.14--16 & 191 & 472 & 360 & 1,023 & 1,023 \\
S+ & E.20--22 & 247 & 469 & 362 & 1,078 & 1,078 \\
LG+ & E.26--28 & 166 & 477 & 350 & 993 & 993 \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

\subsection{Interpretation of the comparison}

For LG+ the three tours visit 8, 32 and 20 items. They carry 525, 2,995 and 1,818 units
against a limit of 3,000. The minimum stock after picking is zero in every cycle. Each tour
costs at most 500. The second cycle leaves only five units of vehicle capacity unused.

The joint plan costs 967, a reduction of 26 units or 2.62\% relative to 993. The published
optimum is also 967. This reproduces the reported separation between the heuristic and the
optimum for one file under the stated registration. It establishes neither time units nor the
conventions used for the large warehouse. The accompanying data contain the reconstructed
tours and the cell registration code.

\section{A limitation of nested tour bounds}

Appendix D of [2] counts necessary visits and then routes the sets of slots with at least
one, at least two, and so on. The following example concerns this nesting step. It does not
imply that any particular numerical entry reported by the authors is incorrect.

\textbf{Proposition 3.} \emph{Even with exact minimum visit counts and optimal tours for
every layer, the sum of the nested tour costs need not be a lower bound on the joint
optimum.}

\emph{Proof.} Cross aisles lie at heights 0 and 10. The depot is at the origin. Put A at (0,
4), B at (5, 8), C at (5, 2) and D at (10, 4). Each slot has capacity two, initial stock one
and six units available in reserve. Demand is (2, 2, 0) for A and B, (2, 0, 0) for C and (0,
2, 0) for D. Vehicle capacity is five and the cycle limit is 500. The last cycle has no
demand.

\begin{resultblock}
\begin{center}
\begin{tikzpicture}[x=0.235cm,y=0.235cm,font=\small]
  \foreach \shift/\service/\cost/\fillA/\fillB/\fillC/\fillD in {%
    0/ABCD/48/black/black/black/black, 15/AB/30/black/black/white/white,
    30/ABC/30/black/black/black/white, 45/ABD/44/black/black/white/black%
  } {
    \begin{scope}[shift={(\shift,0)}]
      \foreach \x in {0,5,10} {\draw[gray] (\x,0) -- (\x,10);}
      \foreach \y in {0,10} {\draw[gray] (0,\y) -- (10,\y);}
      \coordinate (A) at (0,4);
      \coordinate (B) at (5,8);
      \coordinate (C) at (5,2);
      \coordinate (D) at (10,4);
      \fill (-0.36,-0.36) rectangle (0.36,0.36);
      \foreach \slot/\marker in {A/\fillA,B/\fillB,C/\fillC,D/\fillD}
        {\draw[fill=\marker] (\slot) circle[radius=2.1pt];}
      \node[left=3pt] at (A) {A};
      \node[right=3pt] at (B) {B};
      \node[right=3pt] at (C) {C};
      \node[right=3pt] at (D) {D};
      \node at (5,-2.8) {\service\ (\cost)};
    \end{scope}
  }
  \draw[gray] (27.5,10.5) -- (27.5,-4.1);
  \node[font=\small\itshape] at (12.5,-5.3) {Nested groups};
  \node[font=\small\itshape] at (42.5,-5.3) {Feasible regrouping};
\end{tikzpicture}
\end{center}
\resultcaption{Figure~1}{
Each panel shows one service set on the same aisle network. A square denotes the depot, solid
points indicate service and open points indicate omitted slots. Parentheses give exact travel
distances from enumeration of all visit orders, including the return to the depot.}
\end{resultblock}

A and B require two visits each. C and D require one each. Let \(f(S)\) be the shortest
closed tour serving set \(S\). The nesting step gives

\begin{equation}
f(\mathrm{ABCD}) + f(\mathrm{AB}) = 48 + 30 = 78.
\end{equation}

Serve C in the first cycle and D in the second, while serving A and B in both. This schedule
meets every demand, uses loads of three and five, and gives

\begin{equation}
f(\mathrm{ABC}) + f(\mathrm{ABD}) = 30 + 44 = 74.
\end{equation}

Enumeration of all 4,096 service schedules and the visit orders for each set gives an optimum
of 74. Both schedules make six visits. A fixed service cost adds the same amount to each. In
particular at two distance units per second and 30 seconds per service, the totals are 219
and 217 seconds.  \hfill\(\square\)

\subsubsection*{Why this matters for an optimality claim}

Table G.5 of [2] reports group means relative to the bounding procedure in Appendix D of [2].
The maximum is 9.02\% for 300 items and 20--60 demand. The example rules out a general
guarantee for the nesting step. Our solver conclusions do not rely on it. Supplement S2
separates the two contributions under explicit additional assumptions.

\clearpage
\section*{Supplementary material}
\phantomsection
\addcontentsline{toc}{section}{Supplementary material}
\setcounter{section}{0}
\setcounter{subsection}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supplement.\arabic{section}}

\section{Conditional comparison with Figure 8}

{\small Supplement to \emph{Exact replenishment routing on a sparse warehouse benchmark}.
Przemys\l{}aw Lepiarz, Futuriti Research. References follow the main text.\par}

The archive combines the best feasible plans retained from exploratory searches. Moves
altered refill dates and rerouted the affected cycles. These solutions can be replayed from
their ordered visits. The kit does not reproduce the search history, parameter selection or
runtime for the open files. We report verified plan costs without ranking search algorithms.

For the 40 sparse files, the plotted estimate of 35,458 exceeds 34,254 by 1,204 units
(3.40\%). This comparison uses published group means. The LG order over demanded slots yields
35,430 after rerouting. The largest relative discrepancy between corresponding group means is
1.15\%. A close sum cannot establish identical per-file decisions.

\begin{resultblock}
\resultcaption{Table~S1}{
Costs summed over ten files per demand pattern. The last three columns use all forty files in
the row. The comparator is reconstructed from Figure 8 of [1]. Diff. divides the difference
by that comparator.}
\begin{center}
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\textbf{Per cycle} & \textbf{Uniform} & \textbf{20--40} & \textbf{20--60} & \textbf{20--80} & \textbf{All four} & \textbf{Plot} & \textbf{Diff.} \\
\midrule
25 & 9,945 & 8,623 & 8,319 & 7,367 & 34,254 & 35,458 & 3.40\% \\
50 & 18,253 & 15,972 & 15,701 & 13,754 & 63,680 & 65,199 & 2.33\% \\
75 & 26,123 & 23,101 & 21,232 & 19,545 & 90,001 & 92,427 & 2.62\% \\
100 & 33,034 & 29,488 & 27,444 & 25,768 & 115,734 & 119,100 & 2.83\% \\
150 & 44,871 & 39,557 & 37,408 & 35,486 & 157,322 & 162,873 & 3.41\% \\
200 & 51,769 & 50,071 & 47,664 & 45,985 & 195,489 & 203,700 & 4.03\% \\
250 & 59,131 & 57,621 & 54,565 & 54,672 & 225,989 & 235,975 & 4.23\% \\
300 & 65,576 & 63,521 & 62,240 & 61,820 & 253,157 & 265,000 & 4.47\% \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

The matrix total is \textbf{1,135,626}. The plotted replenishment times imply approximately
\textbf{1,179,732}. The difference is 44,106 (3.74\%). All 32 matrix means lie below the
plotted values. Reading the vector coordinates on the vertical scale and rounding to tenths
is consistent with averages of ten integer tour totals. Decreasing each unrounded reference
mean by 0.05 leaves a minimum separation of approximately 1.43\%. This sensitivity check
addresses graph reading alone.

\begin{resultblock}
\begin{center}
\begin{tikzpicture}[x=1.98cm,y=0.78cm,font=\small]
  \foreach \tick in {0,...,5} {
    \draw[gray!45] (\tick,-0.45) -- (\tick,3.54);
    \node[above] at (\tick,3.58) {\tick};
  }
  \node[left=9pt] at (0,0) {20--80};
  \draw (1.43328,0) -- (4.15058,0);
  \foreach \value in {1.43328,2.358,2.55266,3.2499,3.64185,4.11281,4.15058} {
    \draw[fill=white] (\value,0) circle[radius=2pt];
  }
  \fill (2.21662,0) circle[radius=2.2pt];
  \node[left=9pt] at (0,1) {20--60};
  \draw (2.27796,1) -- (4.30799,1);
  \foreach \value in {2.27796,2.51159,2.57375,3.41587,3.87416,4.12391,4.30799} {
    \draw[fill=white] (\value,1) circle[radius=2pt];
  }
  \fill (3.72642,1) circle[radius=2.2pt];
  \node[left=9pt] at (0,2) {20--40};
  \draw (2.54439,2) -- (4.58731,2);
  \foreach \value in {2.54439,3.09983,3.29901,3.56185,4.20517,3.997,4.58731} {
    \draw[fill=white] (\value,2) circle[radius=2pt];
  }
  \fill (4.10365,2) circle[radius=2.2pt];
  \node[left=9pt] at (0,3) {Uniform};
  \draw (2.49337,3) -- (4.80504,3);
  \foreach \value in {2.85273,2.49337,2.82403,3.39103,4.34935,4.6674,4.80504} {
    \draw[fill=white] (\value,3) circle[radius=2pt];
  }
  \fill (3.36216,3) circle[radius=2.2pt];
  \node[font=\small\itshape] at (2.5,-0.92)
    {Relative reduction from the plotted group mean (\%)};
\end{tikzpicture}
\end{center}
\resultcaption{Figure~S1}{
Conditional differences from the plotted LG(H+) means, by demand pattern. Each row has eight
markers, one per demand size. Filled markers denote the nominal 25-item group. The segments
show the observed range, not confidence intervals.}
\end{resultblock}

\section{How much of the gap could be due to the heuristic?}

The numerical comparison in S1 is conditional. In particular, dividing the 3.40\% pooled
saving by an average of published percentages would mix different denominators and weights.
Here we derive a conditional lower estimate without assuming that each file contributes the
same amount.

\subsubsection*{Assumptions}

Suppose each plotted group refers to our ten files and uses our objective and constraints.
For file \(i\), let \(H_{i}\) be the historical heuristic cost, \(C_{i}\) the joint optimum
from Table 1, and \(L_{i}\) the value used as a lower bound. Assume \(0<L_i\le C_i\le H_i\).
Assume further that Table G.5 of [2] averages \(100(H_i-L_i)/L_i\) within each group. We
explicitly condition on this normalization.

\subsubsection*{Decomposition}

Split the numerator into the loss of the heuristic, \(H_i-C_i\), and the slack of the bound,
\(C_i-L_i\). In each group \(g\), the first contribution to the mean in percentage points
satisfies

\begin{equation}
10\sum_{i\in g}\frac{H_i-C_i}{L_i}
\ge \frac{10(H-C-0.5)}{\max_{i\in g} C_i}.
\tag{S1}
\end{equation}

Here H is ten times the plotted mean rounded to tenths, and C is the sum of ten joint costs.
The inequality follows by replacing every denominator by the largest joint optimum in its
group. The subtraction allows a reading error of 0.05 in the plotted mean.

\begin{resultblock}
\resultcaption{Table~S2}{
The four 25-item groups. LG+ here uses the order formed on all demanded slots. Floor is the
lower estimate in (S1), in percentage points. G.5 is the reported group gap in percent.}
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\textbf{Demand} & \textbf{Plot H} & \textbf{Joint C} & \textbf{LG+ here} & \textbf{Max. C} & \textbf{G.5} & \textbf{Floor (pp)} \\
\midrule
Uniform & 10,291 & 9,945 & 10,173 & 1,314 & 5.24\% & 2.629 \\
20--40 & 8,992 & 8,623 & 8,946 & 1,149 & 5.42\% & 3.207 \\
20--60 & 8,641 & 8,319 & 8,703 & 1,050 & 5.20\% & 3.062 \\
20--80 & 7,534 & 7,367 & 7,608 & 903 & 4.34\% & 1.844 \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

The four contributions average at least 2.6855 percentage points before display rounding. The
reported gaps average 5.05\%, or at most 5.055\% with a 0.005-point rounding allowance. Under
the assumptions above, at least 53.1\% of the mean reported gap is attributable to heuristic
loss.

The archive does not establish those assumptions. In particular, Appendix C of the main text
shows that the nesting procedure need not produce a valid bound. If a different denominator
was used or the costs are not comparable, this calculation cannot identify the share of the
historical gap.

\clearpage

\section{Favorable schedules for active-slot LG}

\begin{resultblock}
\resultcaption{Table~S3}{
Returned, Local and Tied LG+ use the same optimal ordered cost. They show travel after
rerouting the returned schedule, the local improvement and the best tied schedule. \(\Delta\)
equals Tied LG+ less Joint. Best of 4 takes the minimum of Tied LG+ and the three other
returned policies in Table 2.}
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\textbf{ID} & \textbf{Demand} & \textbf{File} & \textbf{Joint} & \textbf{Returned} & \textbf{Local} & \textbf{Tied LG+} & \textbf{\(\Delta\)} & \textbf{Best of 4} \\
\midrule
120 & 20--40 & 0001 & 845 & 861 & 861 & 855 & 10 & 855 \\
121* & 20--40 & 0002 & 995 & 1,017 & 1,011 & 1,011 & 16 & 1,008 \\
122 & 20--40 & 0003 & 1,149 & 1,173 & 1,157 & 1,155 & 6 & 1,155 \\
123 & 20--40 & 0004 & 736 & 769 & 769 & 761 & 25 & 753 \\
124 & 20--40 & 0005 & 714 & 728 & 728 & 728 & 14 & 728 \\
125 & 20--40 & 0006 & 734 & 768 & 758 & 758 & 24 & 758 \\
126 & 20--40 & 0007 & 754 & 779 & 771 & 771 & 17 & 771 \\
127 & 20--40 & 0008 & 927 & 945 & 939 & 928 & 1 & 928 \\
128 & 20--40 & 0009 & 919 & 947 & 939 & 939 & 20 & 933 \\
129 & 20--40 & 0010 & 850 & 882 & 874 & 868 & 18 & 868 \\
130* & 20--60 & 0001 & 880 & 920 & 914 & 908 & 28 & 907 \\
131 & 20--60 & 0002 & 871 & 910 & 897 & 889 & 18 & 889 \\
132 & 20--60 & 0003 & 720 & 732 & 728 & 724 & 4 & 724 \\
133 & 20--60 & 0004 & 876 & 901 & 897 & 897 & 21 & 897 \\
134 & 20--60 & 0005 & 835 & 873 & 873 & 869 & 34 & 868 \\
135 & 20--60 & 0006 & 808 & 837 & 837 & 828 & 20 & 828 \\
136* & 20--60 & 0007 & 1,050 & 1,086 & 1,086 & 1,086 & 36 & 1,075 \\
137* & 20--60 & 0008 & 850 & 867 & 863 & 863 & 13 & 854 \\
138* & 20--60 & 0009 & 664 & 704 & 704 & 698 & 34 & 685 \\
139* & 20--60 & 0010 & 765 & 801 & 797 & 789 & 24 & 787 \\
140 & 20--80 & 0001 & 682 & 691 & 691 & 691 & 9 & 691 \\
141 & 20--80 & 0002 & 664 & 680 & 680 & 672 & 8 & 670 \\
142 & 20--80 & 0003 & 699 & 705 & 705 & 705 & 6 & 705 \\
143 & 20--80 & 0004 & 755 & 767 & 767 & 763 & 8 & 763 \\
144 & 20--80 & 0005 & 846 & 890 & 890 & 884 & 38 & 870 \\
145 & 20--80 & 0006 & 674 & 689 & 689 & 685 & 11 & 685 \\
146 & 20--80 & 0007 & 677 & 688 & 688 & 688 & 11 & 684 \\
147* & 20--80 & 0008 & 740 & 779 & 779 & 773 & 33 & 762 \\
148 & 20--80 & 0009 & 727 & 740 & 736 & 734 & 7 & 734 \\
149 & 20--80 & 0010 & 903 & 939 & 939 & 939 & 36 & 910 \\
150 & Uniform & 0001 & 1,059 & 1,069 & 1,065 & 1,065 & 6 & 1,065 \\
151 & Uniform & 0002 & 963 & 971 & 971 & 967 & 4 & 967 \\
152 & Uniform & 0003 & 1,314 & 1,346 & 1,340 & 1,336 & 22 & 1,320 \\
153 & Uniform & 0004 & 963 & 985 & 985 & 983 & 20 & 978 \\
154 & Uniform & 0005 & 954 & 965 & 965 & 959 & 5 & 959 \\
155 & Uniform & 0006 & 958 & 986 & 986 & 986 & 28 & 974 \\
156 & Uniform & 0007 & 1,055 & 1,085 & 1,073 & 1,073 & 18 & 1,063 \\
157 & Uniform & 0008 & 929 & 947 & 947 & 931 & 2 & 931 \\
158 & Uniform & 0009 & 853 & 866 & 866 & 866 & 13 & 864 \\
159 & Uniform & 0010 & 897 & 920 & 914 & 914 & 17 & 914 \\
\midrule
\textbf{All} &  &  & \textbf{34,254} & \textbf{35,208} & \textbf{35,079} & \textbf{34,939} & \textbf{685} & \textbf{34,780} \\
\bottomrule
\end{tabular}
\end{center}
\end{resultblock}

{\small * The model includes the two objective bounds of Section 5.3. File gives the suffix within
each demand folder. The source table, results/ties.csv, includes first-stage costs, solver
bounds and times. The corresponding plans and logs are in results/tie\_runs/.\par}

\end{document}